\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={An appendix implication and independent checks for bounded prime gaps},pdfauthor={Jinhang Qiu}}
\title{An appendix implication and independent checks\\for bounded prime gaps}
\author{Jinhang Qiu}\date{}
\newcommand{\doi}[1]{DOI: \href{https://doi.org/#1}{\texttt{#1}}}
\begin{document}
\maketitle\vspace{-2.6em}
\begin{abstract}
We isolate a dependency-preserving implication of the Appendix of
Song and Yue's v1 preprint: its original-price zero-slice balance,
first-prime comparison and ordinary comparison imply
$\liminf_{n\to\infty}(p_{n+1}-p_n)\le 158$, without using the endpoint
penalty of that Appendix. The finite zero-slice numerical inequality
is independently checked by outward bounds. The deduction is not
an independent verification of the preprint's analytic distribution
estimates and is not a priority claim. We also record two local
substitutions for zero-free-region calls and quantitative limits of
one alternative based on dense divisors.
\end{abstract}

\section{Statement and scope}
Write $H_1=\liminf_{n\to\infty}(p_{n+1}-p_n)$. We cite section,
definition and lemma numbers from the fixed version \cite{SY}, whose
public listing is dated 15 December 2026 (the PDF is dated 12 December).
Its main result states $H_1\le 162$, and Theorem A.204 states $H_1\le160$.
Here the narrower interval comes from retaining only the first 35 shifts
in the prime count while leaving the 36th shift in the sieve weight.
An independent public line of work also proposes $H_1\le158$:
version 1 of the Glazer-curated project assumes a hybrid large-sieve
estimate; version 2 includes a proposed proof of that estimate and
reports internal but not human expert or formal verification
\cite{Glazer}. We do not assess that separate proof and make no
claim of priority. The distinction here is that the prime count,
not the dimension of the sieve weight, is reduced.

\begin{theorem}[Implication of the stated Appendix comparisons]\label{thm:158}
Use the tuple, trial, normalization and original prices of \cite{SY},
Appendix A. Assume the identification of the zero-slice balance in
A.193 and the analytic comparisons A.188 and A.196--A.197 for smooth
trials on that tuple, with the continuity at zero proved in A.194.
A strict positive zero-slice balance implies $H_1\le 158$.
The finite balance can be obtained from the stronger numbers already
printed in A.75, A.117 and A.180 or from the independent arithmetic
checks in Section~\ref{sec:num}. The implication needs neither a
prime estimate for the last shift nor an estimate for simultaneous
primes at a specified pair of shifts.
\end{theorem}

This is a conditional statement about specified comparisons, not a
claim that GRH alone entails the distribution result. In particular
A.197 invokes several high-modulus comparisons in Section 5; these
are not proved here. This note also does not independently reprove
Song--Yue's Lemma 2.34 or the cited result \cite{OAI}.

\clearpage
\section{The deduction}\label{sec:proof}
Let $h_1<\cdots<h_{36}$ be the tuple of A.182. Explicitly, it is
\begin{center}\small
$0,2,6,8,12,18,20,26,30,32,36,42,48,50,56,62,68,72,$\\
$78,86,90,96,98,102,110,116,120,128,132,138,140,146,152,156,158,162.$
\end{center}
It is obtained by deleting the residues
$(1,1,4,3,5,1,7,9,11,5,13)$ modulo successive primes through 31.
This proves admissibility for these primes; larger primes have more
classes than the tuple has elements. In particular $h_{35}-h_1=158$.

Let $r(n)=\sum_{i\le35}\one_{\mathbb P}(n+h_i)$. For a fixed smooth
nonzero $e\ge0$ supported in a small positive interval for the last
length and for smooth trial index $a$, write $H_{e,a},D_{e,a}$ for
the forms of A.187. There is no factor of 36 converting $r$ into a
total count: A.197 is stated for exactly these 35 detected slots.
Both averages use A.183 and range over $x\le n<2x$ in the fixed
admissible class, with a positive normalization.

The identity in the proof of A.193 is
\begin{equation}\label{eq:balance}
 j(0)-d(0)=J(F,U)-\bigl(D-D_0+\Delta\bigr)-\operatorname{tr}(QM).
\end{equation}
Substituting the original tabulated inequalities into \eqref{eq:balance} gives the strict
lower bound
$.99847577-.000609-.997790=.00007677$.
The non-strict statement of A.193 alone is insufficient here.
Likewise we use what is shown in the \emph{proof} of A.194: the
perturbations of both $j$ and $d$ are $O(t)$ separately. The support
and price changes occur on finitely many length strips that shrink
with $t$. List tests are made on the original list; what changes is
whether they are activated. Bounded marginals allow integration in
one coordinate of each affected argument. This also gives right
continuity by dominated convergence, which is all we need. Choose a
fixed $e$ with positive support contained in an interval on which
$j(t)-d(t)>0$. No singular choice or $x$-dependent concentration is used.

A.196 and A.197 give
\begin{equation}\label{eq:tail}
 \liminf_{a\to\infty}\,\liminf_{x\to\infty}
  \left\langle rH_{e,a}-D_{e,a}\right\rangle_x
 \ \ge\ \int e(t)^2\{j(t)-d(t)\}\,dt>0.
\end{equation}
Here the ordinary comparison has an actual inner limit for each
fixed smooth trial, so subtracting it from the first-prime lower
limit is legitimate. Fix one sufficiently late trial before taking
$x$ large. The common probes in the smoothed forms preserve A.188
(as noted in A.196): $D_{e,a}\ge\max(0,H_{e,a})$. If $r(n)=0$ the
score is $-D_{e,a}\le0$; if $r(n)=1$ it is $H_{e,a}-D_{e,a}\le0$.
Thus \eqref{eq:tail} forces $r(n)\ge2$ somewhere in each sufficiently
late interval. Two primes among the first 35 shifts lie in an
interval of length 158 and contain a pair of consecutive primes at
separation at most 158. Let $x$ increase without bound. This proves
Theorem~\ref{thm:158}. In particular A.189--A.190 and A.198--A.203
are not used. The extra slot remains relevant to the hypotheses of
the ordinary and prime comparisons; the deduction does not delete
it from those forms.

\section{Independent finite check}\label{sec:num}
The checker reconstructs the original-price arithmetic conclusion
from outward inputs; it does not replace a missing component by a
printed assertion. The checks are tied to the fixed v1 PDF
(SHA-256 beginning \texttt{779280bbbbdc387b}). An exact parse of the
published matrix integers reproduces both positive-definiteness
pivot lists used at A.80; this check concerns the finite matrices,
not the arithmetic averaging.
\begin{center}
\begin{tabular}{ll}
\toprule
Quantity or count & Checked bound or completion \\
\midrule
$J(F,U)$, A.75 & $> .99847577925257$ \\
$D-D_0+\Delta$, original price & $< .000579832459068$ \\
$\operatorname{tr}(QM)$, ordinary side & $< .997809899992682$ \\
A.103 finite pair--band records & $1485$ of $1485$ \\
A.179 selected finite modes & $2506$ of $2506$ \\
Original-price strict balance, rounded down\textsuperscript{*} & $.000086046800824544$ \\
\bottomrule
\end{tabular}
\end{center}
{\footnotesize\noindent\textsuperscript{*}Each bound is rounded outwards independently from its exact rational
endpoint. Subtracting the three displayed bounds gives $.000086046800820$;
the last row instead uses the unrounded endpoints in \eqref{eq:balance}.\par}
\medskip
A.103/A.104 are checked with signed finite contractions and separate
frequency tails; A.116 with 24 outward band inputs. The selected
angular calculation uses exact dyadic summation of checked binary64
centers and explicitly pays the full relaxed truncation, physical
projection and arithmetic allowances (at most 119.932, 8 and 12
millionths, respectively). The final join uses rational arithmetic.
The angular centers are numerical inputs with error allowances;
the exact summation does not by itself certify the allowances.

The evidence package verifies the frozen certificate records,
finite matrix arithmetic, counts, guards and assembly from a clean
extraction. This is distinct from rebuilding every projected mode
or proving the analytic frequency/measure comparisons from scratch.
The README identifies the numerical-input provenance and dependencies.

\section{Two zero-free-region calls that can be bypassed locally}
The following two observations are reductions of analytical
hypotheses for specified steps, not a replacement for A.197.

\begin{proposition}[Short-modulus part of 5.58]\label{prop:bv}
In Lemma 5.58 of \cite{SY}, the part with at least one retained total
at most $.21476$ can be handled by classical Bombieri--Vinogradov
with the original divisor weights, without the appeal to Lemma 5.3.
\end{proposition}
\begin{proof}
All compatible moduli $q$ there satisfy $q\le W_0x^{.49996}$; $W_0$
is polylogarithmic by Definition 3.1191. Let $E(q)$ be the maximum
prime-count discrepancy over units on the translated interval. The
classical theorem applied at the two endpoints gives
$\sum_q E(q)\ll_A x(\log x)^{-A}$ for arbitrary fixed $A$ \cite{Bom,Pascadi}.
For any fixed $C$, Cauchy--Schwarz gives
\[
 \sum_q\tau(q)^C E(q)\le
 \left(\sum_q E(q)\right)^{1/2}
 \left(\sum_q\tau(q)^{2C}E(q)\right)^{1/2}.
\]
The second sum is bounded by $x$ times a fixed log power, by
$E(q)\ll x\tau(q)/q$ and harmonic divisor moments. This absorbs
the normalizer $W_0b^{36}/x$ and ensures $o(1)$. We do not retain
the stronger individual discrepancy bound of 5.3.
\end{proof}

\begin{proposition}[Reduced-center step in 5.30]\label{prop:poisson}
With the mean-square estimate 5.14 kept as an input, the use of
5.28 in 5.30 of \cite{SY} can avoid the invocation of 5.9. None of
the scales admitted by Definition 5.16 needs to be removed.
\end{proposition}
\begin{proof}
At that center the $n$ sum is a primitive nonprincipal character
modulo $f$ against a smooth weight, with no Mellin twist $n^{it}$.
On length $U$, completion has no zero dual, and the nonzero Gauss
sums contribute at most
$(U/\sqrt f)\sum_{j\ne0}|\widehat w(jU/f)|\ll\sqrt f$.
Trivial counting improves this to $U$ for a short block. The actual
weight derivatives on the dyadic block have rapid decay in $U/P$;
thus its combined cost $C(P)$ is $\ll^\circ\min(P,\sqrt f)$ for
$P\ge1$, and is $O_A(P^A)$ for $P<1$. Replace $\sqrt P$ by $C(P)$
in the three terms displayed in 5.30 (the first and third contain
$\sqrt{fP}$). With $BV=Z/(GDQP)$, $V\ge1$, magnitudes are bounded,
up to subpowers, by
\[
 \frac{\sqrt f Z}{LG^2DQ^2},\qquad
 \frac{1}{L\sqrt D},\qquad
 \frac{\sqrt f H}{LGDQ}.
\]
Indeed the first acquires $C(P)/P^2\ll^\circ1$ and the third
$C(P)/P\ll^\circ1$. These bounds are admissible by $f\ll R$,
$Z\sqrt R\le Q^2$, and $H\sqrt R\le Q$. This argument neither
establishes the stand-alone bound $C(P)\ll^\circ\sqrt P$ nor removes
the independent twisted smooth-character call to 5.9 inside 5.14.
\end{proof}

\section{Dense divisors: coverage and an obstruction}
A subset of the genuine moduli beyond the classical range can be
handled by the manuscript's existing dense-divisor theorem. Write
$\theta=\log_x q$ and $F_q(y)$ for the sum of lengths of its prime
factors of lengths at least $y$, counted once. On a shell with
left endpoint $w$ and width $10^{-7}$ take
$\delta=.524995-w$, $\omega=(w-.5)_+/2+.000001$ and cutoff slack
$10^{-6}$. For the shells $.49999\le w\le .524971$, the inequalities
of Definitions 2.5 and 2.8 at order three hold. If
$F_q(y)+3y\le .52499$ at every prime of length $y>\delta$, Lemma
3.1277 gives the third-order divisibility needed for Lemma 2.31.
In particular, genuine allowed moduli with all prime lengths at
most $.02498$ meet this test by adding the two 5.45 inequalities.
This is a sufficient subset criterion.

\begin{proposition}[Two elementary necessary conditions]
If $q$ is triply $x^\delta$-densely divisible and its two largest
prime lengths are $y_1\ge y_2$, then
$y_1\le\theta/4+3\delta/4$ and $y_1+y_2\le\theta/2+\delta$.
\end{proposition}
\begin{proof}
Request the split of order $(1,1)$ at target $x^{\theta/2+\delta/2}$.
Both resulting factors have length at most $\theta/2+\delta/2$.
In a singly dense factor containing a prime of length $y$, the
other factors have total length at least $y-\delta$ (take the
single-divisor target just below that prime). This gives the first
inequality. If $y_1+y_2>\theta/2+\delta$, the two primes have to lie
in different factors. Apply that same necessity to each factor and
add to obtain $\theta\ge2(y_1+y_2)-2\delta$, a contradiction.
\end{proof}

These conditions obstruct direct use of the order-three estimate
on the entire two-list family of 5.46.
For example, each of two lists may have total $.26248$, with one
prime length $.1499$, nine near $.01$, and small lengths totalling
$.02258$. A dyadic ladder of two lengths $5\cdot 10^{-10}2^j$ for
each $0\le j\le23$, four more of size $5\cdot 10^{-10}$ and one
length $.005802783$ realizes the small part. For $\epsilon=10^{-9}\le y\le .057$, let
$A(y)$ denote the mass of lengths at least $y$ in one list.
Checking $A(y)+1.5y<v=.26248$ at the two endpoints and at all
factor lengths in the interval suffices: the expression rises
between successive downward jumps, with the larger value at a
jump included. The check is rational. Also $A(.057)=.1499<.1997$.
The strict margins allow approximation by distinct primes in
disjoint lists as $x$ grows, even when several limiting lengths
coincide. Indeed one may take primes in $[x^s,2x^s]$ for each
fixed length $s$ and apply the prime number theorem.

For order three, Definitions 2.5 and 2.8 require
$\theta\le 1/2+2\omega-\epsilon'$ for a positive slack $\epsilon'$
and $240\omega+80\delta<3$. Hence
$\delta<1.5(.525-\theta)$. The following numbers are limiting
exponents; the strict gap absorbs the $o(1)$ from the prime choices.

\begin{center}
\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Two-list modulus & $\theta$ & $y_1+y_2$ & Ceiling for $\theta/2+\delta$\\
\midrule
Product of both lists & $.52496$ & $.2998$ & $.26254$\\
Enlarged as in 5.46 & $[.52497999,.52498]$ & $.2998$ & $.26252001$\\
\bottomrule
\end{tabular*}
\end{center}
The enlargement uses only primes of length at most $10^{-9}$, so
neither of the two largest lengths changes. In both rows the
second necessary condition fails. This obstructs a uniform use of
this order-three theorem on the admitted family; it says nothing
about the actual prime discrepancy for an individual modulus.

\paragraph{Scope of verification.}
The local arguments leave the twisted smooth-character estimate
inside 5.14 and the other high-modulus inputs to A.197 in place.
The logical implication in Theorem~\ref{thm:158}, the finite
balance check and these two local substitutions have separate
hypotheses.

\paragraph{AI assistance.}
GPT-6.3 Astra and other AI tools contributed to the research,
proof development, computations, writing and internal checks.
Gemini assisted with revision. These checks are not human peer review.

\end{document}